\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks
\title{Bounds for the vertex index of convex bodies}
\author{Alon Schejter}
\date{Research draft \quad 16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The supremum of the vertex index among bodies with centroid zero exceeds the value for the Euclidean ball by a fixed positive proportion, uniformly in dimension at least two. For origin-symmetric bodies we obtain strict inequality in dimension two and all dimensions at least five, with an explicit additive improvement of order $n^{-1/2}$ in high dimension. We give upper bounds of $5.15935\,n^{3/2}$ in the symmetric case and $C n^{5/3}\sqrt{\log(2n)}$ in the centered case.
\end{abstract}

\section{The extremal problem}
Write $B=B_2^n$, let $p_K$ be the gauge of a convex body with $0$ in its interior, and put
\[
 V(K)=\inf\left\{\sum_i p_K(v_i): K\subseteq\conv\{v_i\}\right\},
\]
where the infimum is over finite lists. Bezdek and Litvak \cite{BL} conjectured the value of $V(B)$. The distinct question considered here asks whether the ball maximizes $V$. Throughout, centered means that the centroid is zero.

Put
\[
 S_n=\sup_{K=-K}V(K),\qquad A_n=\sup_{\operatorname{bar}(K)=0}V(K).
\]
\begin{theorem}\label{main}
There are absolute constants $\epsilon>0$ and $C<\infty$ such that for every $n\ge2$,
\[
 (2+\epsilon)n^{3/2}\le A_n\le Cn^{5/3}\sqrt{\log(2n)},\qquad
 2n^{3/2}\le S_n\le5.15935\,n^{3/2}.
\]
The lower inequality for $S_n$ is strict if $n=2$ or $n\ge5$. For $n\ge10^6$ we obtain
\[
 S_n>2n^{3/2}+\frac{2\cdot10^{-46}}{\sqrt n}.
\]
\end{theorem}

For $A_n$ the improvement follows for large $n$ from Theorem~\ref{thm:uniform}. Reducing $\epsilon$ to cover the finitely many remaining dimensions uses the next theorem. The explicit improvement for $S_n$ in Section~\ref{sec:quantitative} tends to zero. We leave open whether $\liminf S_n/n^{3/2}>2$, as well as the strict lower inequalities for $S_3$ and $S_4$.

\begin{theorem}\label{ordinary}
For every $n\ge2$ there are smooth, strictly convex, centered $K$ arbitrarily close to $B$ with
\[
 V(K)> V(B)=2n^{3/2}.
\]
One may take $K=-K$ for $n=2$ and all $n\ge5$.
\end{theorem}
In dimension two, Barritz \cite{Bar} reports $V(H)=3+2\sqrt2$ for the affine-regular hexagon and a uniform improvement on the upper bound of six. These would give $3+2\sqrt2\le S_2<6$. The preprint describes the results as provisional. Our proof near the disc is independent of the hexagon calculation.

The symmetric upper estimate refines the $O(n^{3/2})$ result of Gluskin and Litvak \cite{GL}. The centered estimate improves the quadratic bound of Brazitikos, Chasapis and Hioni \cite{BCH}. Both constructions use determinant maximization. In the symmetric case we allow different lengths on opposite rays. In the centered case a short additional list of Gaussian points controls the directions where the initial list gives a poor approximation.

The proof of Theorem~\ref{ordinary} uses finite arithmetic checks in dimensions five through 99 for the symmetric examples. The accompanying scripts reproduce these checks. The estimates in Sections~\ref{sec:quantitative} and~\ref{sec:uniform} are analytic and independent of these computations.

\section{Rigidity and a sufficient condition}
Here are the details of the ball estimate from \cite{AS}, to make the argument self-contained. Triangulate each facet of a polytope $P\supseteq B$ without adding vertices. Sample a boundary simplex $F$ proportionally to the volume of $\conv(0,F)$. Let $X$ be its outer unit normal divided by its supporting distance, and let $J_i$ indicate that the vertex $v_i$ belongs to the simplex as a vertex. The divergence theorem for constants and linear functions, using the simplex centroid, gives
\[
 \E X=0,\qquad \E\left[X\left(\sum_i J_i v_i\right)^\top\right]=I.
\]
Hence $C=\E XX^\top$ is positive definite with trace at most one. Multiplying by $C^{-1/2}$ and taking traces gives
\[
 n^{3/2}\le\tr C^{-1/2}
 \le\sum_i |v_i|\sqrt{\operatorname{Var} J_i}
 \le\tfrac12\sum_i |v_i|.
\]
The first inequality follows by convexity and the second by Cauchy--Schwarz. Equality forces $C=I/n$, $\E J_i=1/2$, and
$\sqrt n\langle v_i/|v_i|,X\rangle=2J_i-1$. Consequently there are $2n$ vertices of length $\sqrt n$ and every $-v_i$ satisfies every facet inequality. Thus $P=-P$, and the matrix identity gives $\sum_i v_iv_i^\top=2nI$. The vertices are $\pm\sqrt n\,q_i$ for an orthonormal basis $Q=(q_i)$. Conversely any such polytope attains equality.

For an orthogonal matrix $Q$ and a continuous function $f$ on the sphere write
\[
 A_Q f=\frac1{2n}\sum_{i=1}^n(f(q_i)+f(-q_i)),\qquad
 D_Q f=\E_0 f(Qs/\sqrt n)-A_Q f ,
\]
where $\E_0$ uses uniform signs $s\in\{-1,1\}^n$. Call a sign law admissible if $\E s=0$ and $\E ss^\top=I$. Set
\[
 G_Q f=\max_{\text{admissible laws}}\E f(Qs/\sqrt n)-A_Q f.
\]
These functions of $Q$ are continuous by compactness. In particular a strict inequality for every $Q$ is uniform.

\begin{lemma}\label{test}
Suppose $G_Q f>0$ for every $Q$. After a sufficiently close smooth approximation of $f$, the bodies of support function $1+tf$, translated to their centroids, satisfy Theorem~\ref{ordinary} for small $t>0$. Even functions give symmetric examples.
\end{lemma}
\begin{proof}
Uniform approximation preserves strictness and can preserve evenness. For smooth $f$, the spherical Hessian of $1+tf$ plus $(1+tf)I$ is positive definite for small $t$, giving a smooth strictly convex body. Its radial function is $1+tf+O(t^2)$, by minimizing the ratio of the support to the directional cosine. Integration in polar coordinates gives a centroid $tv+O(t^2)$. Replacing $f$ by $f-\langle v,\cdot\rangle$ leaves $G_Q$ unchanged. Thus after centering the support and radial functions are $1+tf+O(t^2)$ with the adjusted $f$.

Suppose instead that along $t\downarrow0$ some enclosing polytopes have cost at most $2n^{3/2}$. An optimum exists since each actual vertex costs at least one, bounding the count, and the cost bounds all positions. Take a convergent subsequence with fixed count. The limit encloses $B$ and has cost at most $2n^{3/2}$. Every limiting point has norm at least one, so none is redundant. By rigidity the count is $2n$ and the limit is a regular cross-polytope.

After labeling the pairs, take the polar decomposition of their half-difference matrix divided by $\sqrt n$. Thus the vertices are
\[
 v_i^\pm=\sqrt n\,Q(\pm(I+A)e_i+Be_i),\qquad A=A^\top,\quad
 r^2=\|A\|_F^2+\|B\|_F^2\to0.
\]
Here $Q$ may vary, and $B$ in this proof denotes the matrix of scaled midpoints. Projecting the Euclidean lengths onto $\pm Qe_i$ and expanding the gauge gives
\begin{equation}\label{cost}
 \tr A/n\le t A_Qf+o(t).
\end{equation}
For $C_s=A+B\diag(s)$ the polar vector of the facet selected by $s$ is $Q(I+C_s)^{-\top}s/\sqrt n$. These are facets since all opposite vertices satisfy the corresponding inequalities strictly by continuity. Containment gives
\begin{equation}\label{fac}
 \frac{|(I+C_s)^{-\top}s|^2}{n}\le 1-2t f(Qs/\sqrt n)+o(t).
\end{equation}
The numerator on the left is
\[
 n-2s^\top C_s s+|C_s^\top s|^2+2s^\top C_s^2s+O(r^3).
\]
If $r=O(t)$ the quadratic terms are negligible. Otherwise pass to a subsequence with $r/t\to\infty$ and $(A,B)/r\to(D,E)$. Dividing the first-order inequalities by $r$ gives
\[
 s^\top D s+s^\top E{\bf1}\ge0,\qquad \tr D\le0 .
\]
The uniform average of the first expression is $\tr D$, so it vanishes for all $s$. Comparing coefficients gives $D$ diagonal and $E{\bf1}=0$. For $L_s=D+E\diag(s)$ we have $L_s s=Ds$. Under every admissible law,
\[
 \E|L_s^\top s|^2=\|D\|_F^2+\|E\|_F^2,\qquad
 \E s^\top L_s^2s=\|D\|_F^2.
\]
Indeed the cross term in the first identity is linear in $s$, as is $s^\top E\diag(s)Ds$ in the second. The quadratic contribution is therefore positive to order $r^2$, uniformly over the laws. In both cases averaging \eqref{fac} under a maximizing law and using $\E s^\top C_s s=\tr A$ gives $tG_Q f\le o(t)$ by \eqref{cost}. This contradicts uniform strictness.
\end{proof}

\section{Centered examples in dimensions at least three}
For an odd cubic $F$, let $Z(F)$ consist of frames for which $s\mapsto F(Qs/\sqrt n)$ is linear on the sign cube. Outside $Z(F)$ a triple product of distinct signs has a nonzero coefficient. The two laws with densities $1\pm s_i s_j s_k$ relative to uniform measure are admissible. They change the cubic mean by opposite amounts and leave all even means unchanged. Thus if an even $g$ has $D_Qg>0$ throughout $Z(F)$, compactness gives
\[
 G_Q(F+\eta g)>0\quad\text{for all }Q
\]
for sufficiently small fixed $\eta>0$. Indeed the maximum absolute triple coefficient is bounded below away from a neighborhood of $Z(F)$.

Take $F(x)=x_1^3$ and $w=Q^\top e_1$. The triple coefficients are proportional to $w_iw_jw_k$, so on $Z(F)$ only two coordinates can be nonzero. For $g_0=-x_1^4$,
\[
 D_Qg_0=\frac{(n+2)\sum_i w_i^4-3}{n^2}\ge\frac{n-4}{2n^2}
 \qquad(Q\in Z(F)).
\]
This proves the assertion for $n\ge5$. For $n=3$ take $g=\tfrac{13}{10}x_1^4-x_1^6$. Writing $w=(a,b,0)$ up to permutation and $p=a^2b^2$, the differences for $x_1^4,x_1^6$ are $(10p-2)/9,(39p-8)/27$, respectively. Thus $D_Qg=1/135$.

\subsection*{The four-dimensional case}
Put
\[
 F_\epsilon=x_1^3+\epsilon(x_1 x_2^2+x_3^3),\quad
 h=-x_1^2\sum_{j=2,3}(x_j^2-1/6)^2.
\]
We will take $g=g_0+\delta h$. Consider the compact set of limits of frames in $Z(F_\epsilon)$ as $\epsilon\downarrow0$. These belong to $Z(F)$, where $D_Qg_0\ge0$. Equality requires $w=(1,1,0,0)/\sqrt2$ after permuting and changing signs. Write the limiting columns as
\[
 (e_1+a)/\sqrt2,\quad(e_1-a)/\sqrt2,\quad c,\quad d,
 \qquad b=(c+d)/\sqrt2,\quad z=(c-d)/\sqrt2.
\]
Then $a,b,z$ are an orthonormal basis of $e_1^\perp$. On the converging frames the triple coefficients $123,124$ give $w_3,w_4=O(\epsilon)$. Thus in $134,234$ the contribution of $x_1^3$ is $O(\epsilon^2)$. Dividing by $\epsilon$ and adding and subtracting the limiting equations gives
\[
 c_2d_2=0,\quad a_3 c_3 d_3=0,\quad\text{or equivalently}\quad
 b_2^2=z_2^2,\quad a_3(b_3^2-z_3^2)=0 .
\]
With $R(u)=(u-1/3)^2$ direct averaging yields
\[
 16D_Q h=\sum_{j=2,3}\left[R(a_j^2)-\tfrac12(R(b_j^2)+R(z_j^2))\right].
\]
If $b_2^2=z_2^2>0$, orthogonality gives $b_3^2=z_3^2$ also when $a_3=0$. The sum then equals $\tfrac34\sum_{j=2,3}R(a_j^2)>0$, since two orthogonal rows of length three cannot both have all entries of modulus $1/\sqrt3$. If $b_2=z_2=0$, the first summand is $1/3$ and the second is at least $-1/6$, using $a_3=0$. Hence $D_Q h>0$ at every equality frame in the limit set. By compactness choose $\delta>0$ small enough for strict positivity of $D_Q g$ throughout the limit set. Then choose $\epsilon>0$ small enough for strict positivity on $Z(F_\epsilon)$. The cubic argument and Lemma~\ref{test} finish the proof for centered bodies in dimension four.

\section{A symmetric planar example}
Take the support function
\[
 h_t(\alpha)=1+t\cos(6\alpha)-2t^2\cos(12\alpha).
\]
It has positive radius of curvature for small $t$. Suppose we have minimizers of cost at most $4\sqrt2$ along $t\downarrow0$. By the compactness argument above they approach a square up to rotation. All four sides must support the body. Indeed, if a side misses it, move one endpoint a little toward a contact point on its other incident side, or toward the origin if both sides miss. Strict convexity of the polygon and the slack inequalities persist, and the gauge decreases by convexity since the endpoint lies outside the body. This is the planar sliding argument of \cite{Bar}.

Use the four successive angles of the outer normals as local coordinates. At $t=0$ the cost is $\sum_i\sec((\alpha_{i+1}-\alpha_i)/2)$, with cyclic lifts. Near a square its Hessian is positive definite on the subspace of variations of sum zero. This persists uniformly for small $t$ by smooth dependence of the intersections and gauge. The antipodal quadrilateral has angles $\alpha_{i+2}-\pi$ with the same sum, extending by $\alpha_{i+4}=\alpha_i+2\pi$. These two configurations are close and have the same cost. If distinct, averaging them strictly lowers the cost, since nearby configurations are all feasible. Hence the minimizer is a centered parallelogram.

Write its two consecutive normals at angles $\theta\pm\beta$ where $\beta=\pi/4+d$, $d\to0$. Set $c=\cos6\theta$, $s=\sin6\theta$, $H=(h_t(\theta+\beta)+h_t(\theta-\beta))/2$ and $J=(h_t(\theta+\beta)-h_t(\theta-\beta))/2$. In axes rotated by $\theta$ the two adjacent vertices are
\[
 (H/\cos\beta,J/\sin\beta),\qquad (J/\cos\beta,H/\sin\beta).
\]
Here $H=1+6tdc+2t^2(c^2-s^2)+O((|d|+t)^3)$ and $J=ts+O((|d|+t)^3)$. For a unit vector at angle $\alpha$ its gauge is
\[
 1-t\cos6\alpha+t^2(\cos^2 6\alpha+18\sin^2 6\alpha+2\cos12\alpha)+O(t^3).
\]
This follows by maximizing $\cos(\gamma-\alpha)/h_t(\gamma)$ near $\gamma=\alpha$. The vertex angles are $\theta+ts$ and $\theta+\pi/2-ts$ to first order. Substitution gives the cost divided by $4\sqrt2$ as
\begin{align*}
 &1+\tfrac32d^2+5tdc+t^2(5c^2+\tfrac{41}2s^2)+O((|d|+t)^3)\\
 &\quad=1+\tfrac32(d+\tfrac53tc)^2+t^2(\tfrac56c^2+\tfrac{41}2s^2)+O((|d|+t)^3).
\end{align*}
The quadratic part is uniformly positive definite in $(d,t)$, a contradiction.

\section{A symmetric example in dimension five}
Let $f(x)=-25x_1^4+(125/6)x_1^6$. Arrange $w=Q^\top e_1$ in decreasing nonnegative order by signed permutations. Write $S=\sum w_i^2$, $T=\sum w_i^4$, $U=\sum w_i^6$, and
\[
 P=-S^3+4ST-3U,\qquad C_i=8(10w_i^2-S)\prod_{j\ne i}w_j .
\]
On $S=1$ direct expansion gives $2D_Q f=P$. The admissible densities $1\pm\prod_{j\ne i}s_j$ give twice the difference equal to $P\pm C_i$.

Let $r_j$ have its first $j$ entries one and the rest zero, and $v=2r_4+r_5$. The following table records integer coefficient checks. Substitute $w=\sum_{j=1}^5 y_j d_j$ using the listed columns $d_j$.
\[
\begin{array}{c|c|c|c}
 & (d_j)& \#\text{ positive}&[y_j^6]\text{ in order}\\ \hline
 P+C_1&(r_1,r_2,r_3,v,r_5)&195&(0,2,0,144,0)\\
 P-C_5&(r_1,r_2,r_3,r_4,v)&202&(0,2,0,20,6192)
\end{array}
\]
All remaining coefficients are zero and every $y_i^3y_j^3$ coefficient for $i\ne j$ is positive. These two degree-six multiplications are reproduced by \texttt{check\_symmetric\_5.py}. The two nonnegative cones cover the ordered region, split at $3w_5=w_4$. Thus $G_Q f\ge0$, and the only possible zeros are along $r_1,r_3,r_5$. On the last ray use the density $1+\tfrac13\sum_i\prod_{j\ne i}s_j$, nonnegative since the five products multiply to one. Here $P=-8/25$ and each $C_i=8/25$, so the gain is strict. On the first two rays $D_Q f=0$ and $D_Q(-625x_1^8+750x_1^4)>0$ by substitution. At either ray the cone laws give the same averages as the uniform law for every function of $x_1$, since the product of four signs includes an unused coordinate. Hence each relevant cone law gives a strictly positive difference for the correction in a neighborhood of either ray. Off these neighborhoods the original maximum has a positive minimum. Adding a sufficiently small positive multiple of the correction therefore suffices.

\section{A symmetric example in dimension six}
Define
\[
 f(x)=p(x_1^2),\qquad p(u)=\sum_{i=0}^8 c_i\binom8i u^i(1-u)^{8-i},
\]
where $(c_0,\ldots,c_8)=(0,2920,-3698,4830,-3244,-3675,-4435,3283,0)$. We give a finite positivity certificate. The complete verifier is \texttt{check\_symmetric\_6.py}.

Signs may be taken modulo the common change of sign, represented by $s_1=1$, and symmetrized afterwards. The verifier builds a list of rows of nonnegative integer weights on these 32 representatives, each summing to 96. It checks directly that $\sum_s L_s ss^\top=96I$ for every row $L$. The rows include uniform laws on subsets given by one or two parity conditions and the laws giving weight 16 to one representative and 8 to each representative orthogonal to it.

Use the same ordered $w$ as above, allowing arbitrary nonzero length by homogenization. For $A=6|w|^2$ define
\[
 B_s=A^8p((w\cdot s)^2/A),\qquad C_i=A^8p(6w_i^2/A).
\]
We need a row, or a positive sum of rows, with
\[
 \sum_s L_s\left(6B_s-\sum_{i=1}^6 C_i\right)>0.
\]
By homogeneity restrict $w$ to the simplex with vertices $\rho_i r_i$ where $\rho=(60,42,34,30,26,24)$ and $r_i$ denotes the indicator of the first $i$ coordinates. Every nonzero ordered ray meets this simplex.

For clarity we describe the exact arithmetic underlying the certificate. Expand each homogeneous polynomial of degree 16 in barycentric coordinates by integer multiplication. Divide each coefficient of index $\alpha$ by its multinomial coefficient, multiply by $10^6/21600^8$ and round down to an integer. These are scaled lower bounds for the Bernstein coefficients. For $6B_s-\sum C_i$ take six times the rounded sign array minus the sum of the rounded axis arrays minus six, allowing for all six rounding errors. A strictly positive weighted array proves positivity everywhere on the simplex.

Where this test does not yet succeed the verifier bisects an edge. Replacing vertex $j$ by the midpoint of vertices $i,j$ transforms the array by
\[
 b'_\alpha=2^{-k}\sum_{t=0}^k\binom{k}{t}b_{\alpha+t(e_i-e_j)},\qquad k=\alpha_j.
\]
This follows by multilinearity of the symmetric form representing the polynomial. Rounding down again preserves lower bounds. Both children are checked. Floating point operations guide the choices of laws and edges only. Each accepted leaf is verified by a separate integer dot product with positive entries in the resulting array. The initial products use unbounded integers. The rounded arrays for individual polynomials have absolute entries below $3\cdot10^9$, so the combined bounds stay below $4\cdot10^{10}$ in absolute value. Midpoint sums multiply this by at most $2^{16}$, and the final dot products by at most $101\cdot96$, separately within signed 64-bit range. The run visits 65 nodes with maximum depth nine and verifies all 33 leaves. This proves $G_Q f>0$ and hence the assertion in dimension six.

\section{Symmetric examples in every dimension at least seven}
For $0\le u\le1$ put
\[
 H(u)=\left[(1-1/\sqrt n)u-\sqrt{(1-1/n)(1-u^2)}\right]_+,
 \qquad f(x)=\sqrt n\,|x_1|+n\lambda H(|x_1|),
\]
where $0<\lambda<1$ will be chosen close to one. Again take $w=Q^\top e_1$ decreasing and nonnegative. Put $m=\sum_i w_i/\sqrt n$ and $a=w_1$. Since $H(u)>0$ requires $u^2>(1+1/\sqrt n)/2$, at most one axis contributes to the second term. If $H(a)>0$, then
\[
 A_Q f=m+\lambda H(a)<m+H(a)\le a\le \E_0|w\cdot s|,
\]
where the penultimate inequality follows from Cauchy--Schwarz on the tail. Otherwise $A_Q f=m$. We need only consider the case
\begin{equation}\label{bad}
 \E |w\cdot s|\le m\quad\text{for every admissible law}.
\end{equation}
We show that this forces $w$ sufficiently close to the constant vector. The extra term involving $H$ will then supply the required improvement.

\subsection*{A bound on partial sums}
Put $z_i=\sqrt n\,w_i/m$, so $\sum z_i=n$. Write
\[
 D_i=\sum_{j\le i}(z_j-1),\quad
 V_0=\sum_{i=1}^n(z_i-1)^2=n(m^{-2}-1).
\]
The sequence $D$ is concave with $D_0=D_n=0$. For $k+l=n$, let $s_k$ be the smallest integer of the same parity as $k$ with $s_k\ge\sqrt k$.

\begin{lemma}\label{prefix}
Suppose $t>0$, $kl(t-1)^2>n$ and
\[
 ts_k\le L=\sqrt{l-1+kt^2}\le l-ts_k .
\]
Under \eqref{bad}, if $t>1$ then $D_k\le kl(t-1)/(kt+l)$. If $t<1$ then $D_l\le kl(1-t)/(kt+l)$.
\end{lemma}
\begin{proof}
Consider signs in blocks of sizes $k,l$, with sums $S,T$. Choose a symmetric $S$ on the nearest parity levels bracketing $\sqrt k$ in absolute value, with $\E S^2=k$. Conditional on $S$, choose a real $T_0$ on $-tS\pm L$ with conditional mean zero, possible by the hypotheses. Then $\E T_0^2=L^2-t^2 k=l-1$. Round to the adjacent parity levels in $[-l,l]$ preserving conditional means. The added variance is at most one and Jensen's inequality gives $\E|tS+T|\ge L$. If necessary mix this rounded variable with a fair choice of $\pm l$ to reach $\E T^2=l$, keeping the same conditional mean. This cannot decrease the expectation, by the chord bound for a convex function on $[-l,l]$.

Choose signs uniformly and independently within the two blocks given their sums. They are admissible by the two second moments and $\E ST=0$. For block-constant coefficients $t,1$ we have
\[
 \E|tS+T|\ge L>(kt+l)/\sqrt n
\]
by squaring. The difference between the maximum admissible expectation and the normalized coefficient sum is convex in the two block coefficients and is nonpositive at $(1,1)$ by Cauchy--Schwarz. Consequently the ratio of the two block means of $z$ cannot extend as far as $t$ from one in the indicated direction. Indeed averaging $z$ over within-block permutations preserves \eqref{bad} by convexity and symmetry. If its ratio reached or passed $t$, a convex combination with the all-ones vector would give that ratio, contradicting the strict inequality by homogeneity. This also covers a vanishing block mean. Use the largest $k$ entries as first block for $t>1$, the smallest $k$ for $t<1$. Substitution of the means yields the bounds.
\end{proof}

Let $h$ be the largest nonnegative integer of parity $n$ strictly below $\sqrt n$. We claim that under \eqref{bad} there is a bound depending only on $n$ with
\begin{equation}\label{target}
 V_0\le B_n<\frac{(n-1)h^2}{(\sqrt n+h)^2}.
\end{equation}
For any upper bounds $U_i\ge D_i$ with $U_0=U_n=0$, summation by parts twice gives
\[
 V_0=\sum_{i<n}(z_i-z_{i+1})D_i
 \le\sum_{i=1}^n(z_i-1)(U_i-U_{i-1}),
 \qquad V_0\le\sum_{i=1}^n(U_i-U_{i-1})^2 .
\]

For $n\ge100$ take $k\le n/2$, $l=n-k$, $g=\sqrt{kl/n}$ and $t=1\pm1/g$ when positive. Both feasibility inequalities of Lemma~\ref{prefix} are strict. Indeed $t\le1+\sqrt{2/k}$, whence $ts_k+L\le2\sqrt n+9<l$. To see $t^2(s_k^2-k)<l-1$, check $k=1,2,3$ directly. For $k\ge4$ the left side is bounded by
\[
 4(y+1)(1+\sqrt2/y)^2,\qquad y=\sqrt k.
\]
This is convex in $y>0$, so its maximum on $[2,\sqrt{n/2}]$ occurs at an endpoint. At 2 it is less than 35. At $y=\sqrt{n/2}\ge\sqrt{50}$ it is less than $y^2-1$, since $4(1+\sqrt2/y)^2<y-1$.

Apply the lemma with $|t-1|$ slightly increased and take limits. This gives $D_k\le g/(1+g/l)$ and $D_l\le g/(1-g/l)$, the latter also valid by $D_l\le k$ if $g\le1$. Hence we may use
\[
 U_i=\frac{\sqrt{\min(i,n-i)}}{1-1/\sqrt n}.
\]
Since $(\sqrt{j+1}-\sqrt j)^2\le1/(4j)$ for $j\ge1$, we may take
\[
 B_n=\frac{2[1+(1+\log(n/2))/4]}{(1-1/\sqrt n)^2}
 <\frac{16(n-1)}{81}\le\frac{(n-1)h^2}{(\sqrt n+h)^2}.
\]
The strict inequality holds at 100 and thereafter since the numerator on the left grows with derivative $1/(2n)$ and the denominator increases. The last step uses $h\ge\sqrt n-2$.

For $18\le n\le99$ the following finite calculation uses rational arithmetic. Start with $U_i=n-i$ at interior indices. For each $1\le k<n$ round $\sqrt{n/(kl)}$ strictly upward to the next multiple of $10^{-6}$, say $r$. Test $t=1\pm r$ by the squared inequalities in Lemma~\ref{prefix}, checking signs before squaring, and retain the smallest available bounds. Concavity gives the improved bounds
\[
 A_i=\min_{1\le j<n} U_j\max\{i/j,(n-i)/(n-j)\},\qquad A_0=A_n=0 .
\]
Use $B_n=\sum_{i=1}^n(A_i-A_{i-1})^2$. Rounding $\sqrt n$ strictly upward in the denominator of \eqref{target} still leaves a margin greater than $0.104$ in all 82 cases. The calculation is reproduced by \texttt{prefix\_check.py}.

\subsection*{The remaining finite calculations}
Here are details for $7\le n\le17$. We first describe the checks in \texttt{small\_check.py} for $n=8$ and $10\le n\le17$. Each row supplies a probability law on block sums $S,T$ for the largest $k$ and smallest $l=n-k$ coordinates. Symmetrize under $(S,T)\mapsto(-S,-T)$. The script checks parity, range, probabilities and the three moments $k,l,0$ of $S^2,T^2,ST$, so uniform choices within blocks give admissible signs. Conditional Jensen and \eqref{bad} give
\begin{equation}\label{two}
 \E |S+T+(S/k-T/l)D_k|\le\sqrt n .
\end{equation}
The expression is convex in $D_k$, so any positive test value where it exceeds $\sqrt n$ bounds $D_k$ from above, as zero satisfies the inequality. The script uses 24 bisections of $[0,l]$, keeping the trivial upper bound if needed. It then applies the concavity and summation bounds above. Square roots used as upper bounds are rounded strictly upward at scale $10^{-8}$.

For $n=16$ use the following refinement. Write $G_{ij}=\min(i,j)-ij/n$. The centered sequence $z-1$ is the sum of the centered indicators of the first $i$ positions with weights $c_i=z_i-z_{i+1}\ge0$. These indicators have Gram matrix $G$, and $D_j=\sum_i c_i G_{ij}$. By the triangle inequality,
\[
 \sqrt{V_0}\le\sum_i c_i\sqrt{G_{ii}}
 \le(U_5+3U_9)\max_{1\le i<n}\frac{\sqrt{G_{ii}}}{G_{i5}+3G_{i9}}.
\]
The resulting bounds for $V_0$, rounded upward, in dimensions $8,10,11,12,13,14,15,16,17$ respectively are
\[
 1.170,\ 1.202,\ 1.338,\ 1.352,\ 1.325,\ 1.384,\ 0.973,\ 1.404,\ 1.118 .
\]
Each satisfies \eqref{target}.

For $n=7,9$ work first with $\lambda=1$ on the compact set of frames with $H(a)=0$. Suppose no admissible law beats $m$. Then \eqref{bad} holds. If $V_0\le B_n$, the left side of \eqref{two} may be increased by
\[
 \Pr\{|S+T|=n\}\left[n(\sqrt n-1)-\sqrt{n(n-1)B_n}\right]_+
\]
while preserving the inequality. Indeed, on this event the extra term of $f$ is $nH(m)$, and the conversion from the scale of $f$ to \eqref{two} multiplies it by $\sqrt n/m$. The extra term is nonnegative elsewhere. Start with zero extra term and repeat the calculation three more times, each time using the previous bound. The checker \texttt{cap\_check.py} rounds the added term downward. Successive upper bounds rounded upward are
\[
 \begin{array}{c|cccc}
 7&1.258&0.989&0.632&0.151\\
 9&1.709&1.160&0.473&0.001
 \end{array}
\]
so \eqref{target} holds under this supposition. The next argument gives a contradiction for $\lambda=1$ on that compact set. Continuity then permits $\lambda<1$ sufficiently close to one on the same set, while $H(a)>0$ was handled directly.

\subsection*{Completing the construction}
Use exchangeable signs whose sum has magnitude $n$ with probability $p=(n-h^2)/(n^2-h^2)$ and magnitude $h$ otherwise, choosing the overall sign fairly. Its second moment is $n$, so this law is admissible. With $y=h/\sqrt n$, Jensen's inequality conditional on the sum gives
\[
 \E f(Qs/\sqrt n)\ge (1-p)ym+p(\sqrt n\,m+n\lambda H(m)).
\]
This exceeds $m$ if
\[
 \lambda H(m)/m > d_n=\frac{(\sqrt n-1)(n-h)}{n(\sqrt n+h)}.
\]
But by \eqref{target},
\[
 \frac{H(m)}m\ge 1-\frac1{\sqrt n}-\frac{\sqrt{(n-1)B_n}}n
 >1-\frac1{\sqrt n}-\frac{(n-1)h}{n(\sqrt n+h)}=d_n .
\]
Thus one fixed $\lambda<1$ sufficiently close to one works for all frames. Smooth even approximation and Lemma~\ref{test} prove the remaining assertion of Theorem~\ref{ordinary}.

\subsection*{Why this test stops in dimensions three and four}
For even $f$ the sign law can be symmetrized under $s\mapsto-s$. In dimension three all nonconstant even sign monomials have degree two and have zero expectation. Thus the law after symmetrization is uniform and $G_Q f=D_Q f$. The average of $D_Q f$ over rotations is zero. In dimension four the only additional even monomial is $s_1s_2s_3s_4$. The symmetrized admissible laws are mixtures of the two uniform parity classes. Each class, divided by two in length, consists of an orthonormal basis and its negatives. Choose a frame $Q$ maximizing $A_Q f$ over all frames. Neither parity class can then improve on this average, so $G_Q f\le0$. These arguments exclude the strict first-order test for even perturbations in these two dimensions. They say nothing about higher-order changes or bodies far from the ball.

\section{Quantitative estimates near the ball}\label{sec:quantitative}

The compactness argument near the ball gives no scale for the perturbation.
We first estimate the distance of a nearly optimal enclosure to a regular
cross-polytope. The estimate controls arbitrary enclosing polytopes,
including those with no symmetry. We then give an even function for which
the gain in the sign averages is uniform in the dimension.

\begin{lemma}\label{lem:quant-stability}
Let $P\supseteq B_2^n$ be a polytope with vertices
$v_i=\sqrt n\,a_i u_i$, $|u_i|=1$, $a_i>0$. Put
\[
 \delta=\frac{\sum_i|v_i|}{2n^{3/2}}-1,\qquad
 h=\sqrt{n\delta},\qquad D=\sum_i a_i u_i u_i^\top.
\]
If $h\le 10^{-2}$, then $\|D\|_{\rm op}\le4$.
If $n\ge10^6$ and $\delta\le10^{-8}/n^2$, there are exactly $2n$
vertices, which can be labeled so that for some orthogonal $Q$,
\[
 v_i^\pm=\sqrt n\,Q\big(\pm(I+A)e_i+B e_i\big),\quad
 A=A^\top,\quad \|A\|_F\le36h,\quad\|B\|_F\le16h.
\]
Every choice of one vertex from each pair is a facet.
\end{lemma}

\begin{proof}
Use a compatible triangulation of the boundary with no new vertices,
for example a pulling triangulation with a fixed order on the vertices.
Use the boundary simplex $F$, polar vector $X$, indicators $J_i$ and
matrix $C$ of the ball estimate. Write
\[
 \sigma_i=2J_i-1,\qquad Y=C^{-1/2}X,\qquad L=(nC)^{-1/2}.
\]
Then $\E YY^\top=I$ and $\sqrt n X=L^{-1}Y$. Recall that
$\E X=0$, $\E[X(\sum J_i v_i)^\top]=I$ and $\tr C\le1$.
In particular $\sum_i a_i \E[\sigma_i Y]u_i^\top=2L$. The trace estimate
gives $n\le\tr L\le n+h^2$. Since $\tr L^{-2}\le n$, the eigenvalues $d$
of $L$ satisfy
\[
 \sum_d\frac{(d-1)^2(2d+1)}{2d^2}
 =\tr L-n+\tfrac12(\tr L^{-2}-n)\le h^2.
\]
Each summand is at least $(d-1)^2/d$. For $h\le10^{-2}$ this places
every $d$ between $.98$ and $1.02$, and both $\|L-I\|_F$ and
$\|L^{-1}-I\|_F$ are at most $2h$.
Taking the trace in the indicator identity also gives
\begin{equation}\label{eq:quant-errors}
 \sum_i a_i \E(u_i^\top Y-\sigma_i)^2
 =2\sum_i a_i-4\tr L\le4h^2.
\end{equation}
By Bessel's inequality the squared norm of
$\E[Y(\sigma_i-u_i^\top Y)]$ is at most $\E(\sigma_i-u_i^\top Y)^2$.
Factoring $2L-D$ as the product of the matrix of these columns, weighted
by $\sqrt{a_i}$, and the transpose of the matrix of columns
$\sqrt{a_i}u_i$, we get
\[
 \|2L-D\|_F\le2h\sqrt{\|D\|_{\rm op}}.
\]
This proves $\|D\|_{\rm op}\le4$ and $\|D-2I\|_F\le8h$.

\smallskip\noindent\textit{The number and lengths of the vertices.}
Assume now the stronger hypotheses, so $h\le10^{-7}$ and
$\sqrt n\,h\le10^{-4}$. Each $a_i\ge1/\sqrt n$, since no vertex is
interior to the ball. By \eqref{eq:quant-errors} each individual
$L^2$ error is at most $2n^{1/4}h$. Thus
$p_i=\Pr(J_i=1)\ge.49$, since $\E Y=0$. Also
$\|\sqrt n\,u_i^\top X-\sigma_i\|_{L^2}\le4n^{1/4}h$.
On $J_i=1$ the latter difference is $1/a_i-1$, proving
$.9\le a_i\le1.1$. We now have
\[
 \sum_i \E(u_i^\top Y-\sigma_i)^2\le5h^2,\qquad
 |m-2n|\le\sqrt{5m}\,h ,
\]
where $m$ is the number of vertices. The second inequality follows from
$\sum p_i=n$ and Cauchy--Schwarz. Since $.9m\le\sum a_i=2n+2h^2$,
this forces $m=2n$.

Let $U,W$ have columns $u_i,a_i u_i$, respectively.
We have $\|U\|_{\rm op}\le\sqrt{4/.9}$, hence
\[
 \|\sqrt n\,U^\top X-\sigma\|_{L^2}
 \le\sqrt5\,h+\|U\|_{\rm op}\|L^{-1}-I\|_F\le7h .
\]
Restricting each term again to $J_i=1$ gives
$\|a-{\bf1}\|_2\le 1.1\cdot 7h/\sqrt{.49}=11h$.
Consequently, with $r(F)=\sqrt n\,W^\top X-\sigma$,
\begin{equation}\label{eq:quant-r}
 \E\|r(F)\|_2^2\le400h^2,\qquad \|WW^\top-2I\|_F\le70h .
\end{equation}
Indeed the $L^2$ norm in the first estimate is at most
$(1.1\cdot7+11)h$, and
$WW^\top-D=U\diag(a_i(a_i-1))U^\top$.
For the orthogonal projection $\Pi=W^\top(WW^\top)^{-1}W$
this implies $|\Pi_{ii}-1/2|\le100h$ by comparing
$(WW^\top)^{-1}$ with $I/2$.

\smallskip\noindent\textit{Pairing the vertices.}
Call $F$ good if $\|r(F)\|_2\le.1$. By \eqref{eq:quant-r},
\begin{equation}\label{eq:quant-bad}
 \Pr(F\text{ bad})\le40000h^2,\qquad
 \E[(2+\|r(F)\|_2){\bf1}_{F\text{ bad}}]\le84000h^2.
\end{equation}
Every good simplex is an entire facet, since every omitted vertex
has scalar product at most $-.9$ with $X$. Given a good $F$ and a
vertex $i$ of $F$, let $F'$ denote the neighboring simplex across the
ridge opposite $i$, and $j$ the entering vertex. Let $\omega$ denote
the sampling probability and $X'$ the polar vector for $F'$.
The vector $X-X'$ is nonzero and perpendicular to the linear span
of the common ridge. Comparing the two pyramid altitudes gives
\begin{equation}\label{eq:quant-ratio}
 \frac{\omega(F)}{\omega(F')}=
 \frac{1-v_i^\top X'}{1-v_j^\top X}
 \le 2+\|r(F')\|_2 .
\end{equation}
Each $F'$ has $n$ neighbors, so the total weight of directed transitions
from good to bad, counting all choices of $i$, is at most $84000nh^2$.
Since $p_i\ge.49$, every vertex therefore occurs in a good simplex
with a good neighbor across its opposite ridge.

For a transition from good to good,
\[
 \|(I-\Pi)(e_i-e_j)\|_2\le .1,
\]
by subtracting the two equations defining $r$ and projecting onto
$\ker W$. Squaring shows $\Pi_{ij}<-.49$. There is at most one such
$j$ for each $i$, since $\sum_{j\ne i}\Pi_{ij}^2=\Pi_{ii}-\Pi_{ii}^2
\le1/4$. Thus the transitions pair all the vertices. For each pair
$i,i'$,
\[
 \|\Pi(e_i+e_{i'})\|_2^2
 =2(\Pi_{ii}+\Pi_{i'i'}-1)+\|(I-\Pi)(e_i-e_{i'})\|_2^2
 \le400h+.01 .
\]
It follows that $(I-\Pi)e_i$ is within $.11$ of $(e_i+e_{i'})/2$.

\smallskip\noindent\textit{Controlling the midpoints.}
Write $u(F)$ for the number of pairs represented twice in $F$,
which also equals the number of omitted pairs. If a good $F$ loses
a vertex $i$ of a doubly represented pair, the entering $j$ belongs
to a different pair, so $F'$ is bad. For each fixed $F'$ there are
at most four incoming transitions of this type. Indeed,
\[
 \left\|(I-\Pi)(e_i-e_j)-\tfrac12(I-\Pi)r(F')\right\|_2\le.05 .
\]
Hence the fixed vector $\tfrac12(I-\Pi)r(F')$ lies within $.27$
of $(e_i+e_{i'}-e_j-e_{j'})/2$. Two distinct ordered choices of
the two pairs give vectors at distance at least one, so the ordered
pairs are determined, leaving at most four choices of $i,j$.
The ridge of $F'$ opposite $j$ determines $F$. By
\eqref{eq:quant-ratio} and \eqref{eq:quant-bad},
\[
 \E[u(F){\bf1}_{F\text{ good}}]\le336000 h^2 .
\]
Write the paired columns of $W$ as $M_i\pm H_i$, defining two
$n\times n$ matrices. The half-sums of the paired entries of
$\sigma$ have squared norm $2u(F)$. Thus
\[
 \|M^\top\sqrt n X\|_2^2\le4u(F)+\|r(F)\|_2^2 .
\]
On bad simplices we can use $n\|M\|_F^2$ instead. Since
$\E[nXX^\top]=L^{-2}$, we obtain
\[
 .99\|M\|_F^2\le(4\cdot336000+400)h^2+40000nh^2\|M\|_F^2 .
\]
In particular $\|M\|_F\le1200h$. Now $WW^\top=2HH^\top+2MM^\top$,
so the orthogonal polar factor $Q$ of $H$ satisfies
\[
 \|H-Q\|_F\le\|HH^\top-I\|_F\le35h+(1200h)^2\le36h.
\]

For every sign vector $s$, the vector
$x=(H+M\diag(s))^{-\top}s$ satisfies
$\langle x,M_i+s_i H_i\rangle=1$ and
$|x|\le\sqrt n/(1-1236h)$. At each opposite vertex the corresponding
scalar product is at most $-1+2\|M\|_F|x|<1$. Thus every selection
of one column from each pair gives a simplicial facet of the scaled
polytope. These exhaust the facets because every ridge of such a facet
already has two incident facets in the list, and the facet adjacency
graph of a convex polytope is connected. Hence $u(F)=0$ always.
Using \eqref{eq:quant-r} again in the midpoint estimate gives
$\|M\|_F^2\le400h^2/.99$. In fact the half-sums of the paired entries
of $r(F)$ have squared norm at most $\|r(F)\|_2^2/2$, and now equal
$M^\top\sqrt n X$. Thus $\|M\|_F\le16h$. Taking $A=Q^\top H-I$
and $B=Q^\top M$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:quant-gap}
For every $n\ge10^6$ and every orthogonal $Q$, $G_Q f\ge10^{-5}$ for
\begin{equation}\label{eq:quant-profile}
 R(u)=\min\{.54,18(u-.90)_+\},\qquad
 f(x)=\sqrt n\,|x_1|+nR(|x_1|).
\end{equation}
\end{lemma}

\begin{proof}
By signed permutations we may arrange $w=Q^\top e_1$ in decreasing
nonnegative order. Put $a=w_1$ and $m=\sum w_i/\sqrt n$. At most one
axis contributes to $R$, so $A_Qf=m+R(a)$. For $a\ge.90$ uniform
signs give $\E|w\cdot s|\ge a$, while $m\le .001+\sqrt{1-a^2}$.
On $[.90,.93]$ the difference $a-.001-\sqrt{1-a^2}-R(a)$ decreases,
and on $[.93,1]$ it increases. At $.93$ it exceeds $.02$.
Henceforth $a<.90$ and the axis mean is $m$.

For $m\le.57$ uniform signs suffice since $\E|w\cdot s|\ge1/\sqrt3$
by interpolation between the first and fourth moments, using
$\E(w\cdot s)^2=1$ and $\E(w\cdot s)^4\le3$.
For $m\ge.93$ let $k$ be the largest integer of parity $n$ at most
$.9\sqrt n$. Use exchangeable signs with sum of magnitude $n$ with
probability $p=(n-k^2)/(n^2-k^2)$ and magnitude $k$ otherwise, choosing
the overall sign fairly. The second moment of the sum is $n$, so
this law is admissible. On the first event $|w\cdot s|=\sqrt n\,m$
and $R(m)=.54$. Conditional Jensen on the second event gives
\[
 \E f(Qs/\sqrt n)-m
 \ge pn\left(.54-m\,\frac{(\sqrt n-1)(n-k)}{n(\sqrt n+k)}\right).
\]
Here $pn\ge.19$, and the fraction is at most $1/1.898$, as required.

Suppose $.57\le m\le.93$ and $a\ge.01$. Put
$b=(\sqrt n\,m-a)/(n-1)$, $t=a/b$ and $L=\sqrt{n-2+t^2}$.
Then $.569/\sqrt n\le b\le1.0001/\sqrt n$, $t\le2\sqrt n$ and
$t+L<n-1$. Take a fair first sign $s_1$. Conditional on it choose
a variable on $-ts_1\pm L$ with mean zero. Its second moment is
$n-2$. Round to adjacent integers of parity $n-1$ preserving the
conditional mean, adding at most one to the second moment.
If needed, mix with a fair choice of $\pm(n-1)$ to obtain conditional
second moment $n-1$. Neither step decreases the expected absolute
value after adding $ts_1$, by convexity. Given the resulting integer
$T$, choose the remaining signs uniformly with sum $T$.
This law is admissible by the conditional moments. Thus
\[
 \E|w\cdot s|\ge b\,\E|ts_1+T|\ge bL,\qquad
 (bL)^2-m^2=\frac{n-1}n(a-b)^2-b^2>7\cdot10^{-5}.
\]
Since $bL\le1$ by Cauchy--Schwarz, this is sufficient.

It remains to handle $.57\le m\le.93$ and $a<.01$.
Choose $k$ on the two parity levels of $n$ bracketing $\sqrt n$ so
that $\E k^2=n$, using $k=\sqrt n$ when available. Randomly permute
the indices, assigning a plus sign to the first $k$ and matching
the rest into pairs. Give the two indices of each pair opposite
signs. Write the signed sum before an overall random change of sign as
\[
 Z=X+\sum_j\epsilon_j d_j,\qquad Y=\sum_j d_j^2,
\]
where $X$ is the sum of the unpaired entries of $w$, $d_j$ is the
difference in pair $j$, and $\epsilon_j$ specifies its orientation.
Conditional on the permutation and $k$, the orientations will be
unbiased and pairwise independent. Then the resulting signs, after
the fair overall change, are admissible. Indeed all pairwise moments
are those of the construction with independent orientations, whose
law is exchangeable and whose sign sum has second moment $n$.

For each $k$, sampling without replacement gives
\[
 \E[X\mid k]=mk/\sqrt n\le.932,\quad
 \operatorname{Var}(X\mid k)\le k/n\le.001002,\quad
 \E[Y\mid k]=\frac{n-k}{n-1}(1-m^2)\ge.134.
\]
Since $0\le Y\le1$, Chebyshev's inequality gives
\[
 \Pr(Y\ge.09,\ X\le1.2)\ge .134-.09-.001002/.268^2>.029.
\]
Outside this event use independent orientations. On the event, greedily
form 64 disjoint groups of differences, ending each group as soon as
the sum of its squares reaches $.0013$. Each group uses at most
$.0014$, since $|d_j|<.01$, and $64\cdot.0014<.09$.
Draw independent fair orientations and reverse all orientations in
each group when necessary to make its sum nonnegative. Multiply the
orientations in group $i$ by $\xi_i$, independently of the initial draw.
The 64 signs $\xi_i$ are all equal with probability $1/64$, each
common sign equally likely, and otherwise uniformly balanced.
They are unbiased and pairwise independent by the second moment of
their sum. Thus the orientations remain pairwise independent, since
products within a group are unchanged and products across groups
have mean zero. Unused orientations remain independent and fair.

By the same fourth moment estimate as above, the expected sum of
the 64 nonnegative group magnitudes is at least
$64\sqrt{.0013/3}>1.33$. When every $\xi_i$ is negative, an event of
conditional probability $1/128$, the conditional mean of $Z$ is
therefore at most $-.13$. Since $\operatorname{Var} k\le1$,
$\E X\ge m\sqrt{1-1/n}$. It follows that
\[
 \E|Z|=\E X+2\E(-Z)_+
 \ge m\sqrt{1-1/n}+\frac{2\cdot.13\cdot.029}{128}>m+10^{-5}.
\]
This proves the claimed uniform gain.
\end{proof}

\subsection*{Turning the gap into an explicit bound}
For $n\ge10^6$ take $f$ from \eqref{eq:quant-profile}, $t=10^{-40}n^{-2}$ and
\[
 K=\conv\{(1+t f(u))u:|u|=1\}.
\]
This symmetric body lies between the unit ball and $(1+nt)B_2^n$. We claim
\begin{equation}\label{explicit}
 V(K)>2n^{3/2}(1+10^{-6}t).
\end{equation}
Since $0\le f\le n$ and $f$ is $20n$-Lipschitz in chordal distance, for unit $u$,
\[
 \rho_K(u)\le h_K(u)\le 1+t f(u)+200n^2 t^2 .
\]
Indeed the support evaluated at a point generated by $v$ is at most
$1+t f(u)+20nt|v-u|-|v-u|^2/2$.

Suppose an enclosing polytope had gauge sum at most the right side of \eqref{explicit}. Use Lemma~\ref{lem:quant-stability}. First $\delta\le 2nt$ by the outer inclusion. Thus $\|D\|_{\rm op}\le4$. Since $f(u)\le\sqrt n\,|u_1|+n u_1^2$ and $\sum_i a_i=2n(1+\delta)$,
\[
 \frac1{2n}\sum_i a_i f(u_i)\le
 \sqrt{(1+\delta)D_{11}/2}+D_{11}/2\le4 .
\]
The radial bound and $1/(1+x)\ge1-x$ imply
$\delta\le10^{-6}t+4t+(1+\delta)200 n^2t^2\le5t$.
The full stability conclusion applies. Use the paired coordinates there and write
$r=\|A\|_F+\|B\|_F\le 120\sqrt{nt}$.
Replacing the scaled vertices by $\pm q_i$ changes their average length-weighted $f$ by at most $41\sqrt n\, r$. In fact
$||v|-1|\le |v-q|$ and $|v/|v|-q|\le2|v-q|$ for unit $q$, and the mean displacement is at most $r/\sqrt n$. Projecting onto the paired axes gives
\begin{equation}\label{uppertrace}
 \tr A/n\le 10^{-6}t+t A_Q f+41t\sqrt n\, r+400 n^2t^2 .
\end{equation}

Put $C_s=A+B\diag(s)$, $b=B{\bf1}$ and
$y_s=(I+C_s)^{-\top}s=s+d_s$. The polar constraint gives $|y_s|\le\sqrt n$. For every admissible sign law,
\[
 (\E |d_s|^2)^{1/2}\le(1-r)^{-1}(\E|C_s^\top s|^2)^{1/2}\le2r,
 \qquad C_s s=As+b .
\]
Since $s^\top d_s\le0$ and $d_s=-C_s^\top(s+d_s)$, the negative part of $Z_s=s^\top C_s s$ is bounded by $|d_s|\,|As+b|$. Under uniform signs,
\[
 |b|/\sqrt3\le \E_0|s^\top b|\le\E_0|Z_s|
 \le n\delta+4r(r+|b|).
\]
Here we used the fourth moment bound for a sign sum, the odd part of $Z_s$, and $\tr A\le n\delta$. Hence $|b|\le 4n\delta+16r^2\le 3\cdot10^5 nt$.
For every even admissible law,
\[
 \E d_s\cdot C_s s\le
 -\|A\|_F^2-\langle\diag(B),b\rangle+2r^2(r+|b|).
\]
Indeed substitute $d_s=-C_s^\top s-C_s^\top d_s$ and expand. Terms of odd degree vanish by symmetry, and $\diag(B)$ here denotes the diagonal vector. Consequently
\[
 \E |y_s|^2
 =n-2\tr A-2\E d_s\cdot C_s s+\E|d_s|^2
 \ge n-2\tr A-2r|b|-4r^2(r+|b|).
\]
On the other hand containment of the generating points of $K$ implies
\[
 \frac{\E |y_s|^2}{n}
 \le 1-2t\E f(Qs/\sqrt n)+160t\sqrt n\,r+3n^2t^2 .
\]
Use $(1+x)^{-2}\le1-2x+3x^2$ for $x\ge0$ and the mean displacement at most $4r/\sqrt n$ from $s/\sqrt n$ to $y_s/|y_s|$. Choose a maximizing law, made even by symmetry. Together with \eqref{uppertrace} this gives
\[
 G_Q f\le 10^{-6}+121\sqrt n\,r+402n^2t+
 \frac{r|b|+2r^2(r+|b|)}{nt}< 2\cdot10^{-6},
\]
contrary to Lemma~\ref{lem:quant-gap}. Attainment of the minimum proves \eqref{explicit}. The constants are conservative.

\section{A uniform improvement for centered bodies}\label{sec:uniform}

We use $V(K)$ for the infimum of the total gauge of an enclosing list.
The examples in this section need not be symmetric. All limits in the
proof are along dimensions tending to infinity.

\begin{theorem}\label{thm:uniform}
Fix $0<c<1$. For every sufficiently small $t>0$, in every sufficiently large dimension depending on $c,t$, there is a centered body $K$ such that
\[
 (1-2t)B_2^n\subseteq K\subseteq(1+2t)B_2^n,\qquad
 V(K)>2(1+ct)n^{3/2}.
\]
In particular $\liminf_{n\to\infty} A_n/n^{3/2}>2$.
\end{theorem}

We first prove an asymptotic rigidity statement. A list with nearly minimal
Euclidean cost has most of its cost in pairs of almost opposite directions.
We will also need the fact that many of its supporting hyperplanes are
close to the ball in well-separated directions.

\subsection*{The geometry of almost optimal enclosures}

Let $P$ be a polytope with vertices $v_i=r_i u_i$, where $r_i>0$ and
$|u_i|=1$. Assume
\begin{equation}\label{eq:almost-ball}
 (1-o(1))B_2^n/\sqrt n\subset P,\qquad R=\sum_i r_i\le(2+o(1))n.
\end{equation}
Triangulate the facets using only their vertices, and choose a boundary
simplex with probability equal to the relative volume of its pyramid from
the origin. Let $J_i$ be the indicator that $v_i$ belongs to the simplex
as a vertex, $T_i=2J_i-1$, and $X$ the outward normal divided by the
supporting distance. The divergence theorem applied to constant and
linear functions, using the simplex centroids, gives
\[
 \mathbb E X=0,\qquad
 \mathbb E X\bigg(\sum_i T_i v_i\bigg)^\top=2I .
\]
In particular $C=\mathbb E XX^\top$ is positive definite. Write
$Z=C^{-1/2}X$, $H_i=\mathbb E T_i Z$, and $G=\sum_i r_i u_i u_i^\top$.
Then $|H_i|\le1$ by Cauchy--Schwarz and
\begin{equation}\label{eq:uniform-trace}
 2C^{-1/2}=\sum_i r_i H_i u_i^\top,\qquad
 2n\left(\frac n{\operatorname{tr}C}\right)^{1/2}
 \le 2\operatorname{tr}C^{-1/2}\le R .
\end{equation}
Since $|X|\le(1+o(1))\sqrt n$, we obtain $R=2n+o(n)$ and
\[
 \sum_i r_i\mathbb E|T_i-u_i\cdot Z|^2
 =2R-4\operatorname{tr} C^{-1/2}=o(n).
\]
The sum of $\lambda^{-1/2}+\lambda/2-3/2$ over the eigenvalues of $C$ is
$o(n)$. This nonnegative function vanishes only at one and grows as
$\lambda^{-1/2}$ at zero and as $\lambda/2$ at infinity. It follows by
splitting off any fixed neighborhood of one that all but $o(n)$
eigenvalues are $1+o(1)$ and
$\|C^{-1/2}-I\|_*=o(n)$, where $\|\cdot\|_*$ denotes the trace norm.
Since $|H_i-u_i|^2\le\mathbb E|T_i-u_i\cdot Z|^2$, we have
\[
 \|G-2I\|_*
 \le\sum_i r_i |u_i-H_i|+2\|C^{-1/2}-I\|_*=o(n).
\]
Taking the trace on the span of the $u_i$ with $r_i>3$ shows that
$\sum_{r_i>3}r_i=o(n)$, since the dimension of this span is at most
one third of that sum.

Let $\Pi$ project orthogonally onto the intersection of the subspaces of
$C$ and $G$ with eigenvalues $1+o(1)$ and $2+o(1)$ respectively, further
intersected with the orthogonal complement of the preceding span. More
precisely, choose spectral windows of widths tending to zero slowly enough
to discard only $o(n)$ dimensions. Then $\operatorname{rank}\Pi=n-o(n)$,
$\|\Pi G\Pi-2\Pi\|_{\rm op}=o(1)$, and
\begin{equation}\label{eq:binary-close}
 \sum_i r_i |(I-\Pi)u_i|^2=o(n),\qquad
 \mathbb E\sum_i r_i |T_i-(\Pi u_i)\cdot X|^2=o(n).
\end{equation}
The first estimate follows by taking the trace on the omitted subspace.
For the second, use $\mathbb E ZZ^\top=I$ and
$\|(C^{1/2}-I)\Pi\|_{\rm op}=o(1)$.

\subsection*{Lengths and conditional distributions}

Throughout this argument a property holds for typical indices if the
exceptional indices have total weight $\sum r_i=o(n)$. Estimates tending
to zero for typical indices are uniform on the retained sets, by discarding
exceptional sets with thresholds tending to zero sufficiently slowly.
For typical indices $r_i\le3$, $|\Pi u_i|=1+o(1)$,
$\mathbb P(J_i=1)=1/2+o(1)$ and, with $d_i=C^{-1/2}u_i$,
\[
 \mathbb E|X\cdot d_i-T_i|^2=o(1),\qquad
 b_i=(\Pi u_i)\cdot d_i=1+o(1).
\]
Here the probability estimate uses $\mathbb E Z=0$, and $b_i=(C^{-1/2}\Pi u_i)\cdot u_i$ uses only the action of $C^{-1/2}$ on the retained spectral subspace.

Independently of the simplex, take independent exponential random
variables $E_i$ of mean one, and set
\[
 Y=\sum_i v_i(J_i E_i-1/2),\qquad t_i=(\Pi u_i)\cdot Y .
\]
The density of $Y$ is proportional to
$\exp[-p_P(y+\tfrac12\sum_i v_i)]$. Indeed, on the cone of a simplex
the gauge equals the sum of the positive coefficients in its vertex
basis. The Jacobian of that basis cancels the determinant in the sampling
probability. Almost every sampled point determines its simplex. There the gradient of the translated
gauge is $X$. Conditioning on the simplex gives
\begin{align}
 \mathbb E|\Pi Y|^2
 &=\tfrac14\mathbb E\left|\Pi\sum_i v_i T_i\right|^2+
 \sum_i r_i^2|\Pi u_i|^2\mathbb P(J_i=1) \notag\\
 &\le n+\tfrac12\sum_{r_i\le3}r_i^2+o(n).
 \label{eq:projected-upper}
\end{align}
For the first term use $\left|\Pi\sum_i v_i T_i\right|^2
\le R\|\Pi G\Pi\|_{\rm op}$. The large vertices vanish in the second term.

For a typical index, condition $Y$ on the lines parallel to $d_i$, writing
$y=y_0+s d_i$, $y_0\perp d_i$. The conditional density $\rho(s)$ is
proportional to $e^{-g(s)}$ for a convex function with $g'(s)=X\cdot d_i$
almost everywhere. Choose the leftmost minimizer $M$ of $g$ on the line.
By convexity the conditional integral
\[
 e=\int_{\mathbb R}|\rho'(s)+\operatorname{sgn}(s-M)\rho(s)|\,ds
 =\int_{\mathbb R}\big||g'(s)|-1\big|\rho(s)\,ds
\]
has expectation $o(1)$ over lines. Integrating the first-order equation
on each half-line gives
$\|\rho-\rho(M)e^{-|\cdot-M|}\|_1\le e$.
Indeed the error on each half-line is a convolution of the residual with
the one-sided exponential kernel of integral one. By normalization,
$\|\rho-\tfrac12e^{-|\cdot-M|}\|_1\le2e$. Moreover $T_i$ differs from
$\operatorname{sgn}(s-M)$ with probability $o(1)$, since on that event
$|g'(s)-T_i|\ge1$ almost surely.
Consequently the joint law of $(t_i,T_i)$ is within $o(1)$ in total
variation of
\begin{equation}\label{eq:laplace-pair}
 (W_i+b_i L,\operatorname{sgn}L),\qquad
 W_i=(\Pi u_i)\cdot(y_0+M d_i),
\end{equation}
where $L$ is independent of the line and has density $e^{-|s|}/2$.

We claim
\begin{equation}\label{eq:length-test}
 \mathbb E t_i^2\ge 2+(r_i^2-1)_+-o(1)
\end{equation}
for typical indices. To see uniformity, take any sequence of retained
indices along which the second moments are bounded. Pass to a subsequence
with $r_i\to r$ and $W_i$ converging in law to $W$, possible by tightness
from \eqref{eq:laplace-pair}. Lower semicontinuity gives
$\liminf\mathbb E t_i^2\ge 2+\mathbb E W^2$.
Conditionally on $J_i=1$, $t_i$ has the independent summand
$r_i|\Pi u_i|^2 E_i$. The conditional limit has law $W+E$, where $E$ is
an independent exponential of mean one. Taking absolute values of
characteristic functions gives
\[
 \frac{|\mathbb E e^{isW}|}{\sqrt{1+s^2}}\le
 \frac1{\sqrt{1+r^2s^2}}.
\]
Expansion at zero yields $\operatorname{Var}W\ge r^2-1$, proving
\eqref{eq:length-test}.

Sum \eqref{eq:length-test} with weights $r_i$ and use
$\sum_i r_i\mathbb E t_i^2\le(2+o(1))\mathbb E|\Pi Y|^2$
and \eqref{eq:projected-upper}. Since $\sum_{r_i\le3}r_i=2n+o(n)$,
\[
 \sum_{r_i\le3} r_i\big[1-r_i+(r_i^2-1)_+\big]\le o(n).
\]
The bracket is nonnegative and vanishes only at one. Thus $r_i=1+o(1)$
for typical indices. The summed inequalities are now equalities up to
$o(n)$, so $\mathbb E t_i^2=2+o(1)$ for typical indices as well. In the
preceding subsequence argument this forces $W=0$ almost surely. Hence
for every sequence of retained indices
\begin{equation}\label{eq:sign-limit}
 (t_i,T_i)\ \longrightarrow\ (L,\operatorname{sgn}L)
 \quad\hbox{in distribution}.
\end{equation}

\subsection*{Pairing the vertices}

Denote the retained set by $I$, so $|I|=2n+o(n)$, and set
$c_{ij}=(\Pi u_i)\cdot u_j$. For $i,j\in I$,
$\mathbb E T_i T_j=c_{ij}+o(1)$ uniformly, by the $L^2$ approximations
by $u_i\cdot Z,u_j\cdot Z$. For distinct such indices the only possible
limits of $c_{ij}$ are zero and $-1$. Indeed suppose $c_{ij}\to c$
with $0<|c|<1$. The event $J_j=1$, $T_i=-\operatorname{sgn}c$ then has
limiting probability $(1-|c|)/4>0$. On this event $t_i$ contains the
independent summand $r_j c_{ij} E_j$, and the remainder is tight since
$t_i$ is tight. The unbounded exponential tail gives a probability
bounded away from zero that $t_i$ has sign opposite to $T_i$ and
$|t_i|>1$, contradicting \eqref{eq:sign-limit}. If $c=1$, condition on
$J_i=J_j=1$, which differs from $J_i=1$ by probability $o(1)$. Two
independent exponential summands with coefficients tending to one bound
the limiting characteristic function in modulus by $1/(1+s^2)$,
contradicting the exponential limit in \eqref{eq:sign-limit}.

For all but $o(n)$ indices $i\in I$,
\[
 \sum_{j\notin I} r_j c_{ij}^2=o(1).
\]
Indeed the weighted sum over $i$ is at most
$\|\Pi G\Pi\|_{\rm op}\sum_{j\notin I}r_j=o(n)$.
For each remaining $i$, $\sum_{j\in I,\ j\ne i}r_j^2 c_{ij}^2=1+o(1)$
by $\Pi G\Pi=2\Pi+o(1)$ in operator norm.
If there is no partner with $c_{ij}\to-1$ along a subsequence, we can
pass to a subsequence with $\max_{j\in I,\ j\ne i}|c_{ij}|\to0$.
Condition on the simplex and on all exponentials except those with
$j\in I$, $j\ne i$. The conditional variance of $t_i$ is
\[
 D=\sum_{j\in I,\ j\ne i} r_j^2 c_{ij}^2 J_j\le1+o(1),\qquad
 \mathbb E D=1/2+o(1).
\]
With probability bounded below, $D\ge1/4$ and the conditional mean is
bounded in absolute value by a fixed constant, since $\mathbb E t_i^2$
is bounded. On this event the centered sum divided by $\sqrt D$ converges
uniformly in distribution to a standard normal. This follows from
Berry--Esseen since the sum of absolute third moments after normalization
is at most a constant times $\max_{j\in I,\ j\ne i}|c_{ij}|$.
Both tails beyond any fixed constant therefore have positive limiting
lower bounds, again contradicting \eqref{eq:sign-limit}.

Thus all but $o(n)$ indices in $I$ have a partner in $I$ with
$u_i+u_j=o(1)$ in norm. No index in $I$ can have two such partners, as
their mutual scalar product would tend to one. This gives disjoint
pairs up to $o(n)$ exceptional indices. In particular, for any sequence
of odd functions $f$ on the respective spheres with uniformly bounded
supremum norms and Lipschitz constants,
\begin{equation}\label{eq:uniform-odd}
 \sum_i r_i f(u_i)=o(n).
\end{equation}

\subsection*{Many separated supporting directions}

We measure separation on the sphere by
$d_\pm(u,v)=\min(|u-v|,|u+v|)$. Continue to assume
\eqref{eq:almost-ball}. Suppose $\eta>0$ tends to zero and
\begin{equation}\label{eq:uniform-mass}
 \mathbb P\{|X|\ge(1-\eta)\sqrt n\}\ge p_0>0 .
\end{equation}
Here $p_0$ is fixed. We claim that there are at least $\exp(0.2n)$ directions $X/|X|$
satisfying this bound and separated by $d_\pm>0.06$ for all sufficiently
large $n$. By \eqref{eq:binary-close}, we may restrict attention to
outcomes with $\sum_i r_i |T_i-(\Pi u_i)\cdot X|^2=o(n)$ uniformly,
retaining probability at least $p_0/2$. For two retained normals whose
directions have $d_\pm\le0.06$, choose a sign $\tau$ such that
$|X-\tau X'|\le(0.06+o(1))\sqrt n$. The weighted triangle inequality and
$\|\Pi G\Pi\|_{\rm op}\le2+o(1)$ give
\[
 \sum_{i\in I}r_i |T_i-\tau T'_i|^2
 \le (2\cdot0.06^2+o(1))n .
\]
Thus the signs on $I$ differ in fewer than $0.01n$ positions up to
simultaneous reversal. The number of possible subsets of $I$ in such
a neighborhood is at most
$2\sum_{j\le0.01n}\binom{3n}{j}\le\exp(0.08n)$.

Each simplex occurs with probability
$|\det(v_i:J_i=1)|/(n!\operatorname{vol}P)$. The denominator is at least
$1.4^n$ for large $n$ by Stirling's formula and \eqref{eq:almost-ball},
since $(n!\operatorname{vol}(B_2^n/\sqrt n))^{1/n}\to\sqrt{2\pi/e}$.
By Hadamard's inequality the sum of the numerators for any prescribed
subset on $I$ is at most
\[
 (1+o(1))^{|I|}\prod_{i\notin I}(1+r_i)=\exp(o(n)).
\]
Here each simplex is determined by its vertices. A maximal separated
subset covers the retained normals by such neighborhoods. Their total
probability is at least $p_0/2$, and $\log(1.4)-0.08>0.2$, proving the claim.

\subsection*{A simultaneous choice of perturbation}

Fix $0<c<d<\beta<1$ and $0<t<10^{-10}$. We will use $n$ sufficiently large depending on $t$.
Consider all ordered lists $W$ of at most $4n^2$ points of the lattice
$n^{-3}\mathbb Z^n$ in $[-4n,4n]^n$. There are at most
$\exp(O(n^3\log n))$ such lists. For each list put
\[
 D(W)=\{u\in S^{n-1}:(1-\beta t)\sqrt n\, u\cdot w\le1
 \text{ for every }w\in W\}.
\]
Whenever $D(W)$ contains $\lceil e^{0.2n}\rceil$ directions separated by
$d_\pm>0.06$, select one such family in advance.
We construct an odd function $f$ with $|f|\le1$, Lipschitz constant at
most 2000 in Euclidean distance, taking the value one at some member of
every selected family.

Let $\sigma$ be normalized spherical measure and $a_n(r)$ the measure
of a cap of chordal radius $r$. For fixed $0<r<1$,
\[
 a_n(r)^{1/n}\longrightarrow r\sqrt{1-r^2/4}.
\]
This follows by integrating the coordinate density proportional to
$(1-s^2)^{(n-3)/2}$ over $s\ge1-r^2/2$.
Choose a Poisson number of independent uniform centers with mean
$N=e^{-0.08n}/a_n(0.019)$. Let $F$ be the maximum of their radial bumps,
each equal to one up to distance $0.019$ and decreasing linearly to zero
at distance $0.020$, with value zero beyond. Use $F=0$ if no center is
chosen, and put $f(u)=F(u)-F(-u)$. At a given $u$ it suffices to have
a center within $0.019$ of $u$ and none within $0.020$ of $-u$. The
probability of this event is
\[
 (1-e^{-e^{-0.08n}})\exp(-Na_n(0.020))\ge\tfrac14e^{-0.08n}
\]
for large $n$. Within each family these events are independent by
disjointness of the caps and Poisson sampling. The probability of missing
one fixed family is at most $\exp(-e^{0.12n}/4)$, so a union bound handles
every list simultaneously. We can also require at most $2N$ centers,
by Markov's inequality. Fix such a realization.

Define
\[
 K_0=\operatorname{conv}\{(1+tf(u))u:u\in S^{n-1}\},
 \qquad K=K_0-\operatorname{bar}(K_0).
\]
The centroid shift has norm at most $e^{-0.005n}$ for all large $n$.
Indeed $(1-t)B_2^n\subset K_0\subset(1+t)B_2^n$. Outside the union of
caps of radius $0.0203$ about the centers and their negatives, both
the radial and support functions equal one. The radial point $u$ itself
is present and any generator of length above one has directional cosine
at most $1-(0.0003)^2/2$ with $u$, so its scalar product with $u$ is
below one. The union has measure at most
$4N a_n(0.0203)\le e^{-0.01n}$ by the cap estimate. Integrating the
radial function in polar coordinates bounds the centroid norm by
$e^{-0.01n}(1+t)^{n+1}/(1-t)^n$, as required.

Uniformly on the sphere,
\begin{equation}\label{eq:uniform-cost}
 p_K(u)\ge 1-t f(u)-O(t^2)-O(e^{-0.005n}).
\end{equation}
To see this, the support in direction $u$ of the generator at $v$ is
at most $1+tf(u)+2000t|v-u|-(1-t)|v-u|^2/2$.
Maximize over $v$, account for the centroid shift and use
$p_K(u)\ge1/h_K(u)$.

\subsection*{Completing the uniform lower bound}

If the assertion fails for this $c$, choose $t\downarrow0$ for which there are arbitrarily large bad dimensions and take such dimensions tending to infinity so rapidly that $n^{-1}=o(t^2)$. A minimizing list
exists by compactness since every actual vertex costs at least one and
bounded cost bounds all positions. Divide its vertices by $\sqrt n$ to
obtain $P$ with $K/\sqrt n\subset P$,
$\sum_i r_i p_K(u_i)\le 2(1+ct)n$. The inclusions for $K_0$ and the
centroid estimate give \eqref{eq:almost-ball} with
$|X|\le(1+2t)\sqrt n$. By \eqref{eq:uniform-odd} and
\eqref{eq:uniform-cost},
\[
 R\le 2n(1+ct)+o(tn),\qquad
 \mathbb E|X|^2=\operatorname{tr} C\ge n(1-2ct-o(t)),
\]
where the last step uses \eqref{eq:uniform-trace}. Splitting the second moment at $(1-dt)\sqrt n$ and using
$|X|\le\sqrt n/(1-t-e^{-0.005n})=(1+t+o(t))\sqrt n$, we have
\[
 \mathbb P\{|X|\ge (1-dt)\sqrt n\}\ge (d-c)/(1+d)-o(1).
\]
By \eqref{eq:uniform-mass} and the packing argument we obtain at least
$\lceil e^{0.2n}\rceil$ separated directions.

Round the vertices of $P$ to the nearest grid points in the definition of
$W$. The list has at most $4n^2$ entries because the original unscaled
cost bounds their count. All coordinates lie in the specified box by
the bound on $R$. The support error is at most $n^{-5/2}$. Each separated
direction just obtained belongs to $D(W)$, since
\[
 \frac1{(1-dt)\sqrt n}+n^{-5/2}
 \le \frac1{(1-\beta t)\sqrt n}.
\]
Thus some $u\in D(W)$ has $f(u)=1$. In this direction
\[
 \frac{1+t-e^{-0.005n}}{\sqrt n}
 \le h_P(u)\le\frac1{(1-\beta t)\sqrt n}+n^{-5/2},
\]
which is impossible as $t\downarrow0$. This proves the theorem. No numerical threshold for $t$ or the dimension is obtained.

\section{An upper bound for symmetric bodies}\label{sec:upper-sym}

\begin{theorem}\label{thm:sym-upper}
Every origin-symmetric convex body $K\subset\R^n$ admits an enclosure with
at most $2\lfloor1.5212n\rfloor$ vertices and cost at most $5.15935\,n^{3/2}$.
\end{theorem}

We first record an estimate that will also be used for centered bodies.
Given a convex body $K$ with $0\in\operatorname{int}K$ and $m>n$, choose the
columns $x_i\in K$ of an $n\times m$ matrix $X$ to maximize $\det A$, where
$A=XX^\top$. We allow repetitions. A maximizer exists by compactness and
$A$ is positive definite since $K$ spans $\R^n$. Write
\[
 L=A^{-1/2}K,\qquad y_i=A^{-1/2}x_i,\qquad q=\max_{x\in L}|x|^2.
\]
Then $\sum_i y_i y_i^\top=I_n$. For $x\in L$ with $|x|^2=q$, replacing
$y_i$ by $x$ and using the matrix determinant lemma gives the exchange
inequality used in \cite[Lemmas 3.3 and 3.4]{BMV},
\[
 1\ge\det(I_n-y_i y_i^\top+xx^\top)
 =(1-|y_i|^2)(1+q)+\langle y_i,x\rangle^2.
\]
Summing, we get $m\ge(m-n)(1+q)+q$. Retaining the individual bounds as
well gives
\begin{equation}\label{eq:upper-exchange}
 q\le\frac{n}{m-n+1},\qquad 1-|y_i|^2\le\frac1{1+q}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sym-upper}]
In dimension one the endpoints suffice. Suppose $n\ge2$, let $\tau=1.5212$,
$m=\lfloor\tau n\rfloor$ and $k=m-n$, and use the maximizing columns above.
We work with $L$, since applying the same invertible linear map to a body
and an enclosure preserves costs. Each $x\in L$ is the sum of the $y_i$
with coefficients $\langle y_i,x\rangle$ whose absolute values sum to at
most $\sqrt{mq}$ by Cauchy--Schwarz. Thus the points $\pm\sqrt{mq}\,y_i$
enclose $L$. If $q\le1/0.346-1$, their cost is at most
\[
 2m\sqrt{mq}\le 2\tau^{3/2}\sqrt{1/0.346-1}\,n^{3/2}
 <5.15894\,n^{3/2}.
\]
Henceforth $1-|y_i|^2\le0.346$ by \eqref{eq:upper-exchange}. We will allow
the two vertices on each line to have different lengths.

\medskip\noindent\textbf{Translating a cube.}
The map $U:\R^n\to\R^m$ given by $(Uh)_i=\langle y_i,h\rangle$ is an
isometry. Let $E=U(\R^n)$, $F=E^\perp$ and let $Q$ denote the orthogonal
projection onto $F$. In the space $F$ of dimension $k$, put
\[
 v_i=Qe_i,\qquad c_i=|v_i|^2=1-|y_i|^2\le0.346,\qquad
 \sum_i v_i v_i^\top=I_F.
\]
For $s\in F$ define
\[
 D(s)=\min_{\substack{w\in[-1,1]^m\\ Qw=s}}(m-|w|^2),\qquad
 B(s)=\sum_{i=1}^m\frac{s_i^2(1+s_i^2)}{1-s_i^2}.
\]
Set $D(s)=+\infty$ for empty sections and $B(s)=+\infty$ for
$\|s\|_\infty\ge1$. Both functions are measurable, since the finite
sublevel sets of $D$ are projections of compact sets and $B$ is
continuous in the open cube.

For $B(s)<\infty$, orthogonality gives
\[
 \max\{|z|^2:z\in E,\ z+s\in[-1,1]^m\}=m-D(s)-|s|^2.
\]
This number is positive since the section contains a relative
neighborhood of $s$. Set $R=\sqrt{q(m-D(s)-|s|^2)}$ and take the convex
hull $P$ of the points
\[
 \frac{R y_i}{1-s_i},\qquad \frac{-R y_i}{1+s_i},\qquad 1\le i\le m .
\]
If $h\in P^\circ$, then $RUh+s\in[-1,1]^m$. Consequently
$|h|\le1/\sqrt q$, so $h\in L^\circ$ and $L\subseteq P$. Since
$p_L(\pm y_i)\le1$, the cost divided by $2m\sqrt{mq}$ is bounded by
\begin{equation}\label{eq:upper-shift}
 \left(1+\frac1m\sum_i\frac{s_i^2}{1-s_i^2}\right)
 \sqrt{1-\frac{D(s)+|s|^2}{m}}
 \le \exp\left(\frac{B(s)-D(s)}{2m}\right).
\end{equation}
The last inequality follows by taking logarithms and using
$\log(1+u)\le u$.

We will compare two integrals over $F$, with its Euclidean Lebesgue measure,
\begin{align}
 I_B&=\int_F e^{-4|s|^2-16B(s)}\,ds
 \ge(\pi/20)^{k/2}\,(0.991)^m,\label{eq:upper-B}\\
 I_D&=\int_F e^{-4|s|^2-16D(s)}\,ds
 \le(2.048)^m\left(\frac{0.874\cdot0.437}{16}\right)^k.
 \label{eq:upper-D}
\end{align}
Indeed, some $s$ with $B(s)<\infty$ satisfies
$e^{16(B(s)-D(s))}\le I_D/I_B$, by averaging against the normalized
integrand defining $I_B$. Put
\[
 \rho=\frac{0.874\cdot0.437}{16\sqrt{\pi/20}},\qquad t=m/n .
\]
Since $k+1\ge(\tau-1)n$, equations \eqref{eq:upper-exchange}
and \eqref{eq:upper-shift} then bound the normalized cost by
\[
 \frac{2t^{3/2}}{\sqrt{\tau-1}}
 \left(\frac{2.048}{0.991}\right)^{1/32}
 \rho^{(1-1/t)/32}<5.15935.
\]
The logarithmic derivative in $t$ is $3/(2t)+(\log\rho)/(32t^2)>0$
for $t\ge1$, and the value at $t=\tau$ is less than $5.159344$.
It remains to prove the two integral estimates.

\medskip\noindent\textbf{The cost of a shift.}
Let $G$ be Gaussian on $F$ with mean zero and covariance $I_F/40$. Its
$i$th ambient coordinate has variance $c_i/40\le0.346/40$. Define
\[
 H(u)=
 \begin{cases}
 \exp(-32u^4/(1-u^2)),& |u|<1,\\
 0,& |u|\ge1.
 \end{cases}
\]
Since $B(s)=|s|^2+\sum_i2s_i^4/(1-s_i^2)$ in the open cube,
\[
 I_B=(\pi/20)^{k/2}\,\E\prod_i H(G_i)
 \ge (\pi/20)^{k/2}\prod_i\E H(G_i).
\]
To see the inequality, express the factors as integrals of indicators
of their superlevel sets. These are symmetric intervals, so the Gaussian
rectangle inequality of Šidák \cite{Sidak} applies, with degenerate
laws obtained by continuity. For each $i$,
\[
 1-\E H(G_i)
 \le\Pr\{|G_i|>0.4\}+\frac{32}{0.84}\E G_i^4
 <0.0001+\frac{96}{0.84}(0.346/40)^2<0.009 .
\]
Here $0.4$ exceeds $4.3$ standard deviations, and on the remaining
interval we used $1-e^{-u}\le u$ for $u\ge0$. This gives
\eqref{eq:upper-B}.

\medskip\noindent\textbf{An estimate for the section radius.}
Let $f(u)=e^{-16(1-u^2)}$ for $|u|\le1$ and extend it by
$e^{-32(|u|-1)}$ elsewhere. Define
\[
 g(u)=\big(16(1-u^2)-1/2\big)_+ f(u),\qquad
 \mu=\delta_{-1}+\delta_1+g(u)\,du .
\]
Then
\begin{equation}\label{eq:upper-convolution}
 f(u)\le\int_{\R}e^{-32|u-x|}\,d\mu(x).
\end{equation}
Indeed $\ell(u)=e^{-32|u|}$ satisfies
$(-\ell''+32^2\ell)/64=\delta_0$ in the sense of distributions.
The derivative of $f$ jumps by $-64$ at both endpoints. Therefore
$(-f''+32^2f)/64$ has unit masses there, density
$(16(1-u^2)-1/2)f(u)$ in $(-1,1)$, and zero density elsewhere.
Convolving with $\ell$ recovers $f$ by integration by parts. Discarding
the negative part of the density proves \eqref{eq:upper-convolution}.

Write $C=Q B_1^m=\conv\{\pm v_i\}$ in $F$. Its gauge satisfies
$p_C(Qv)\le\|v\|_1$. Given a nonempty section, choose a minimizing
$w$ in the definition of $D(s)$. Then
\begin{align*}
 e^{-16D(s)}=\prod_i f(w_i)
 &\le\int_{\R^m} e^{-32\|w-x\|_1}\,d\mu^{\otimes m}(x)\\
 &\le\int_{\R^m} e^{-32p_C(s-Qx)}\,d\mu^{\otimes m}(x).
\end{align*}
The final bound holds for empty sections as well and is independent
of the chosen $w$. Multiply by $e^{-4|s|^2}$, use Tonelli's theorem for
the nonnegative integrand, and substitute $h=s-Qx$ to obtain
\[
 I_D\le\int_F e^{-32p_C(h)} J(h)\,dh,\qquad
 J(h)=\int_{\R^m} e^{-4|h+Qx|^2}\,d\mu^{\otimes m}(x).
\]

\medskip\noindent\textbf{Volume of the projected cross-polytope.}
We use a cone argument for projections of the cross-polytope, as in
\cite{Ivproj}, retaining the individual column bounds. Triangulate each
facet of $C$ using its own vertices and join each simplex to zero. Write
$W$ for the matrix of the $k$ nonzero vertices of one resulting simplex
in orthonormal coordinates on $F$. Its columns come from distinct
indices, as no facet contains two opposite points. Thus
$WW^\top\le I_F$ in the positive semidefinite order and
$\tr(W^\top W)\le0.346k$. For $\theta$ uniform on the positive orthant
of the unit sphere in $\R^k$ the diagonal second moments are $1/k$ and
the off-diagonal moments are $2/(\pi k)$, by separating the radius and
direction of a vector of independent absolute standard Gaussians. Hence
\[
 \E|W\theta|^2=
 (1-2/\pi)\frac{\tr(W^\top W)}{k}
 +\frac2\pi\frac{|W{\bf1}|^2}{k}
 \le (1-2/\pi)0.346+2/\pi<0.874^2.
\]
For standard Gaussian measure $\gamma_k$, changing variables by $W$,
integrating in the radial direction, then applying Jensen gives
\[
 \gamma_k(W\R_+^k)
 =2^{-k}|\det W|\,\E|W\theta|^{-k}
 \ge(2\cdot0.874)^{-k}|\det W|.
\]
The cones partition $F$ up to null sets. Summing the simplex volumes
$|\det W|/k!$ gives $k!\operatorname{vol}_k(C)\le(2\cdot0.874)^k$.
Since $\{p_C\le r\}=rC$ for $r\ge0$, it follows that
\begin{equation}\label{eq:upper-volume}
 \int_F e^{-32p_C(h)}\,dh
 =\frac{k!\operatorname{vol}_k(C)}{32^k}
 \le (0.874/16)^k.
\end{equation}

\medskip\noindent\textbf{The signed sum.}
Let $\nu=\delta_1+g(a)\,da$ on $[0,1]$. The measure $\mu$ is the sum
of $\nu$ and its reflection. We may thus integrate first over independent
uniform signs $\epsilon_i$, multiplying by $2^m$, then over amplitudes
$a_i$ with product measure $\nu^{\otimes m}$. For fixed amplitudes and
standard Gaussian $Z$ on $F$, the Gaussian characteristic function gives
\begin{align*}
 &\E_\epsilon\exp\left(-4\left|h+\sum_i\epsilon_i a_i v_i\right|^2\right)\\
 &\qquad=\E_Z\left[\cos(\sqrt8\langle h,Z\rangle)
       \prod_i\cos(\sqrt8\,a_i\langle v_i,Z\rangle)\right].
\end{align*}
For $c_i>0$ put $b_i=v_i/\sqrt{c_i}$. Then $\sum_i c_i b_i b_i^\top=I_F$,
omitting zero columns. Taking absolute values and applying the geometric
Brascamp--Lieb inequality \cite[Proposition 2.8]{BLgeom} bounds the last
expression by
\[
 \prod_{i:c_i>0} M(c_i,a_i)^{c_i},\qquad
 M(c,a)=\E|\cos(a\sqrt{8c}\,Y)|^{1/c},\qquad Y\sim N(0,1).
\]
The Gaussian form follows by incorporating the one-dimensional Gaussian
densities into the functions in the Lebesgue form, using
$\sum_i c_i\langle b_i,z\rangle^2=|z|^2$ and $\sum_i c_i=k$.

For $0<c\le0.346$ we claim
\[
 M(c,1)\le0.437,\qquad M(c,a)\le0.58\quad(0.8\le a\le1).
\]
On $[-\pi/2,\pi/2]$ we have $\cos u\le e^{-u^2/2}$. Taking the nearest
multiple of $\pi$ and bounding a maximum by a sum, Gaussian integration
gives
\[
 M(c,a)\le\frac{1}{\sqrt{1+8a^2}}
 \sum_{j\in\mathbb Z}\exp\left(-\frac{\pi^2 j^2}{2c(1+8a^2)}\right).
\]
For $a\ge0.8$ use $1+8a^2\ge6.12$ in the prefactor and $1+8a^2\le9$
in the sum to obtain a bound below $0.572$. For $a=1$ and $c\le0.28$,
the bound is below $0.428$. Both evaluations use
$\sum_{j\ge1}e^{-b j^2}\le e^{-b}/(1-e^{-3b})$ for $b>0$.

For larger $c$ put $Y_0=|\cos(\sqrt{8c}\,Y)|$. The $\pi$-periodic
function $|\cos u|^3$ has mean $4/(3\pi)$ and each complex Fourier
coefficient has magnitude at most this mean. Gaussian smoothing gives
the absolutely convergent bound
\[
 \E Y_0^3\le\frac4{3\pi}\left(1+2\sum_{j\ge1}e^{-16cj^2}\right).
\]
For $0.28\le c\le1/3$, this gives $M(c,1)\le\E Y_0^3<0.435$.
For $1/3\le c\le0.346$, we have $\E Y_0^3<0.4286$ and
$\E Y_0^2=(1+e^{-16c})/2<0.503$. By H\"older's inequality, with
$p=1/c$,
\[
 M(c,1)\le(\E Y_0^2)^{3-p}(\E Y_0^3)^{p-2}
 \le 0.503^{3-1/0.346}\,0.4286^{1/0.346-2}<0.437 .
\]

\medskip\noindent\textbf{Integration over the amplitudes.}
We need
\[
 \int_0^1 g(a)\,da<0.021,\qquad \int_0^{0.8}g(a)\,da<0.001.
\]
For a rational verification, bound $e^{-t}$ from above for $t\ge0$
by its Taylor polynomial of degree 70 at zero. For $b\le\sqrt{31/32}$
this gives
\begin{align*}
 \int_0^b g(a)\,da
 &\le\sum_{j=0}^{70}\sum_{i=0}^j
 \frac{(-16)^j(-1)^i}{j!}\binom ji
 \left(\frac{31 b^{2i+1}}{2(2i+1)}-\frac{16 b^{2i+3}}{2i+3}\right)\\
 &<\begin{cases}
 0.000826,&b=4/5,\\
 0.020737,&b=123/125 .
 \end{cases}
\end{align*}
The remaining interval from $123/125$ to $\sqrt{31/32}$ has length less
than $0.0003$, and $g\le e^{-3/2}<1/4$ there. The function $g$ vanishes
beyond that endpoint. For $0<c\le0.346$ we have
$(0.58/0.437)^c\le1.11$ and $0.437^{-c}\le1.34$. Thus
\[
 \int_0^1 M(c,a)^c\,d\nu(a)
 \le0.437^c(1+1.11\cdot0.021+0.23\cdot0.001)<1.024\cdot0.437^c.
\]
A zero column contributes at most $1.021$. Restoring the factor $2^m$
and using $\sum_i c_i=k$ gives
$J(h)\le(2.048)^m(0.437)^k$ uniformly in $h$. Together with
\eqref{eq:upper-volume} this proves \eqref{eq:upper-D} and completes
the integral comparison.
\end{proof}

\section{An upper bound for centered bodies}\label{sec:upper-centered}

The quadratic estimate of Brazitikos, Chasapis and Hioni
\cite[Proposition 4.1]{BCH} uses a linear number of enclosing points
of gauge at most $Cn$. We distribute the cost over two families. The
first controls the sum of absolute coordinates of a separating
functional in a suitable representation. A smaller Gaussian family then
controls its Euclidean norm after a linear transformation.

\begin{theorem}\label{thm:centered-upper}
Let $K\subset\R^n$ have centroid zero, $n\ge2$. For each integer
$1\le r\le n$, there exists an enclosing polytope with at most
$n+r+Cn/r^{1/3}$ vertices and cost at most
\[
 C\,\frac{n^2\sqrt{\log(2n)}}{r^{1/3}} .
\]
In particular $V(K)\le C n^{5/3}\sqrt{\log(2n)}$ using at most
$2n+O(n^{2/3})$ vertices. For each integer $4\le k\le n$, an
enclosure with at most $n+k$ vertices can be chosen with cost at most
\[
 Cn^2\sqrt{\log(2n)}\max\left\{k^{-1/3},\frac{\sqrt n}{k}\right\}.
\]
Here and below $C$ denotes an absolute constant that may change from
line to line.
\end{theorem}

\begin{lemma}\label{lem:upper-sampling}
Let $D$ be an $m\times m$ matrix of operator norm at most $L$, fix
$t>0$, and let $g_1,\ldots,g_N$ be independent standard Gaussians in
$\R^m$. Write $c=\sqrt{2/\pi}$. For an absolute constant $C_0$, if
$N\ge C_0 L^2t^2\log(2m)$, then with probability at least $3/4$,
\[
 c|Da|\le\frac1N\sum_{j=1}^N|\langle g_j,Da\rangle|+\frac c4
 \qquad\text{for every }a\in T=\{a:\|a\|_1\le3t\}.
\]
\end{lemma}
\begin{proof}
Write $f_j(a)=|\langle g_j,Da\rangle|$ and
$\Delta=\sup_{a\in T}(c|Da|-N^{-1}\sum_j f_j(a))$. This is
nonnegative since $0\in T$. We have $\E f_j(a)=c|Da|$ for fixed $a$.
Replace this expectation by an independent sample average inside the
supremum, which can only increase its expectation by Jensen. Each
difference of paired observations can be multiplied by an independent
uniform sign $\epsilon_j$ without changing the joint law, since the
two samples are exchangeable within each pair. Splitting the supremum
of the difference into two suprema yields
\[
 \E\Delta\le\frac2N\E\sup_{a\in T}\sum_j\epsilon_j f_j(a).
\]

Condition on the Gaussians and on all signs except one. Write $H(a)$
for the sum of the other terms and $v(a)$ for the linear expression
in the remaining absolute value. Twice the conditional expected
supremum equals
\[
 \sup_{a,b\in T}\big(H(a)+H(b)+|v(a)|-|v(b)|\big).
\]
Replacing the last difference by $|v(a)-v(b)|$ gives an upper bound.
By interchanging $a,b$, the resulting supremum equals the one with
last term $v(a)-v(b)$. This removes the absolute value in that
summand. Repeating for all signs and using
$\sum_j\epsilon_jg_j\overset{\rm law}=\sqrt N\,g$ for a standard
Gaussian $g$ gives
\[
 \E\Delta\le\frac{6t}{\sqrt N}\E\|D^\top g\|_\infty
 \le\frac{6tL}{\sqrt N}\sqrt{2\log(2m)}.
\]
Indeed each coordinate has variance at most $L^2$, so the expected
maximum over all coordinates and their negatives is bounded by
$\log(2m)/s+sL^2/2$ for every $s>0$, by the Gaussian exponential
moment. Choose $C_0$ so the last bound on $\E\Delta$ is at most $c/16$,
and apply Markov's inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:centered-upper}]
By an invertible linear change of coordinates assume that a uniform
random vector $U$ on $K$ has covariance $I_n$. Then
\begin{equation}\label{eq:upper-isotropic}
 B_2^n\subseteq K\subseteq RB_2^n,\qquad R=2n.
\end{equation}
For $x\in K$ and a unit vector $u$, integrate $\langle u,z\rangle^2$
over $x/n+(1-1/n)K\subseteq K$. Dividing by the volume of $K$ gives
$1\ge(1-1/n)^n\langle u,x\rangle^2/n^2$. Since
$(1-1/n)^n\ge1/4$ for $n\ge2$, this proves the outer inclusion.
For the inner one set $h=h_K(u)$ and $W=h-\langle u,U\rangle$.
The tail $F(a)=\Pr\{W\ge a\}$ on $[0,\infty)$ is log-concave by the
Brunn--Minkowski inequality applied to the caps. As $F(0)=1$,
log-concavity at $a,b$ between $0$ and $a+b$ gives
$F(a+b)\le F(a)F(b)$. Hence
\[
 1+h^2=\E W^2
 =2\int_0^\infty\int_0^\infty F(a+b)\,da\,db
 \le2(\E W)^2=2h^2,
\]
which gives $h\ge1$ in every direction.

\medskip\noindent\textbf{The first family.}
Fix $m=n+r$ and choose $X,A$ as at the start of
Section~\ref{sec:upper-sym}. Put $L=\sqrt{n/r}$. By
\eqref{eq:upper-exchange}, for every $x\in K$ the vector
$b=X^\top A^{-1}x$ satisfies
\[
 Xb=x,\qquad |b|^2=x^\top A^{-1}x\le n/(r+1)\le L^2 .
\]
For $t>0$ take the $m+1$ points
\[
 \frac mt x_i\quad(1\le i\le m),\qquad -\frac1t\sum_{i=1}^m x_i .
\]
By \eqref{eq:upper-isotropic} their total cost is at most
$(m^2+Rm)/t\le Cn^2/t$. They span $\R^n$ and admit a strictly positive
linear dependence, so their convex hull contains zero in its interior.
For any $u$ having inner product at most one with each of these points,
$a=X^\top u$ satisfies $a_i\le t/m$ and $\sum_i a_i\ge-t$. Thus
\begin{equation}\label{eq:upper-l1}
 \|X^\top u\|_1=2\sum_i(a_i)_+-\sum_i a_i\le3t.
\end{equation}

\medskip\noindent\textbf{Combining two ellipsoid bounds.}
We have both $K\subseteq LX B_2^m$ and $K\subseteq R B_2^n$. Set
\[
 D=L\left(I_m+\frac{L^2}{R^2}X^\top X\right)^{-1/2},\qquad Z=XD .
\]
The matrix $D$ is symmetric with operator norm at most $L$. By singular
value decomposition each positive singular value $\sigma$ of $X$ becomes
$L\sigma/\sqrt{1+L^2\sigma^2/R^2}$ for $Z$. In particular,
\[
 \|Z\|_{\rm op}\le R,\qquad (ZZ^\top)^{-1}=L^{-2}A^{-1}+R^{-2}I_n .
\]
Each term on the right has quadratic form at most one on $K$.
For $x\in K$ the preimage $Z^\top(ZZ^\top)^{-1}x$ therefore has
Euclidean norm at most $\sqrt2$. Taking support functions gives
\begin{equation}\label{eq:upper-combined}
 h_K(u)\le\sqrt2\,|Z^\top u|=\sqrt2\,|DX^\top u|.
\end{equation}

\medskip\noindent\textbf{The Gaussian family.}
Take $N=\lceil C_0 L^2t^2\log(2m)\rceil$ as in
Lemma~\ref{lem:upper-sampling} and add the $2N$ points
$\pm(4/c)Zg_j$. For $u$ in the polar of the enlarged convex hull,
$a=X^\top u$ belongs to $T$ by \eqref{eq:upper-l1} and
$|\langle g_j,Da\rangle|\le c/4$ for all $j$. On the event of the
lemma, $|Da|\le1/2$. Thus $h_K(u)\le1/\sqrt2$ by
\eqref{eq:upper-combined}. By polarity the enlarged convex hull contains
$K$.

For a standard Gaussian $G$ in $\R^n$, the sharp mean gauge estimate of
Bizeul and Klartag, in the form of \cite[Theorem 1.4]{Bizeul}, gives
$\E p_K(G)\le C\sqrt{\log(2n)}$. Indeed, for the present isotropic
normalization the spherical mean is at most $C\sqrt{\log(2n)/n}$,
and the independent radius has expectation at most $\sqrt n$.
Since $ZZ^\top\le R^2I_n$, adding to $\pm Zg_j$ an independent
centered Gaussian of covariance $R^2I_n-ZZ^\top$ gives the law of
$RG$. Conditional Jensen yields
\[
 \E p_K(\pm Zg_j)\le R\,\E p_K(G)\le Cn\sqrt{\log(2n)} .
\]
With probability at least $3/4$, the added cost is at most four times
its expectation. This event and containment hold together with
positive probability. The total cost is therefore at most
\begin{equation}\label{eq:upper-total}
 C\left(\frac{n^2}t+nN\sqrt{\log(2n)}\right)
\end{equation}
for some enclosure with at most $n+r+1+2N$ vertices. Taking
$t=r^{1/3}/\sqrt{\log(2n)}$ gives $N\le Cn/r^{1/3}$, proving the
first assertion. In particular we can set $r=n$.

\medskip\noindent\textbf{A prescribed number of vertices.}
For $4\le k\le n$ put
\[
 r=\lfloor k/4\rfloor,\qquad
 t=\frac{\delta}{\sqrt{\log(2n)}}\min\{k^{1/3},k/\sqrt n\}.
\]
Since $r\ge k/8$ and $\log(2m)\le2\log(2n)$, a sufficiently small
absolute $\delta>0$ gives $C_0L^2t^2\log(2m)\le k/8$. Thus
$r+1+2N\le\lfloor k/4\rfloor+1+2\lceil k/8\rceil\le k$.
Furthermore $N\le 1+Cn t^2\log(2n)/k$ and
$t^3(\log(2n))^{3/2}\le k$ for $\delta\le1$. Substituting these
inequalities in \eqref{eq:upper-total} bounds the cost by $Cn^2/t$,
as asserted.
\end{proof}

In particular, for every fixed $0<\varepsilon<1$, taking
$k=\lfloor\varepsilon n\rfloor$ gives an enclosure with at most
$(1+\varepsilon)n$ vertices and cost
$O_\varepsilon(n^{5/3}\sqrt{\log(2n)})$ for sufficiently large $n$.

\end{document}